\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,xcolor}
\definecolor{linkblue}{RGB}{22,63,107}
\usepackage[colorlinks=true,allcolors=linkblue,bookmarksnumbered=true]{hyperref}
\hypersetup{
 pdftitle={Fixed-function direct sum fails for total Boolean functions in randomized communication},
 pdfauthor={Shiwei Chen},
 pdfsubject={Two-party communication and zero-error internal information},
 pdfkeywords={direct sum, interactive compression, internal information, total Boolean functions}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F_2}
\newcommand{\IC}{\mathrm{IC}}
\newcommand{\Int}{\mathrm{int}}

\newcommand{\TV}{\mathrm{TV}}

\newcommand{\cT}{\mathcal T}
\newcommand{\cX}{\mathcal X}
\newcommand{\cY}{\mathcal Y}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\ind}{\mathbf 1}
\newcommand{\aff}{\mathrm{aff}}
\newcommand{\rate}{\overline R}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rank}{rank}
\title{\bfseries\LARGE Fixed-function direct sum fails for total Boolean\\
functions in randomized communication}
\author{Shiwei Chen\\[3pt]
  \small Nanjing Tech University, Nanjing 211816, China\\
  \small \href{mailto:zabc@njtech.edu.cn}{\texttt{zabc@njtech.edu.cn}}
  \quad \href{https://orcid.org/0009-0001-2523-700X}{ORCID 0009-0001-2523-700X}}
\date{\normalsize December 21, 2026}

\begin{document}
\maketitle
\begin{abstract}
\normalsize
For every $\alpha>0$ there is a finite total Boolean function $f$ for
which all sufficiently long blocks of $N$ instances can be solved using
fewer than $\alpha N R_{1/3}(f)$ bits. On every input vector the
probability of any wrong answer tends to zero. The bit cap holds on
every execution. The same $f$ has an exact protocol of internal
information cost below $\alpha R_{1/3}(f)$ simultaneously for all input
distributions.

We give two independent constructions. In the first, a deterministic
protocol scans for the first differing bit in two strings. Recursion
continues only at a position marked at the same rank in two private
lists. A finite Ramsey argument hides that rank, and a bound on
conditional densities controls how many levels a short conversation
can traverse. In the second, the function asks whether any of $d$
pairs of affine subspaces meet. Private pivot positions permit exact
sampling at information cost $O(d^2)$. We prove a single-copy lower
bound of $\Omega(d^{5/2})$ by resampling colored affine cubes and
constructing a Fourier witness for an OR of matrix tests. Both proofs
include direct whole-vector simulations.
\end{abstract}

\section{The fixed-function question}\label{sec:intro}

How much communication can two players save by waiting until they have
many instances of the \emph{same} problem? Write $R(f)=R_{1/3}(f)$
for the randomized communication cost of one instance. The question
is whether there exists an absolute $\gamma>0$ such that every finite
total Boolean function satisfies
\begin{equation}\label{eq:question}
  \liminf_{N\to\infty}\frac{R(f^N)}{N}\ \ge\ \gamma R(f).
\end{equation}
Here $f^N$ returns all $N$ answers, and the error bound applies to
the vector as a whole. The onset in $N$ can depend arbitrarily on
the function. We disprove \eqref{eq:question} by bounding even the
upper limit. In one construction the exact protocol that explains
the saving uses no randomness at all.

\subsection{Model and statements}

The two inputs to $f\colon\cX\times\cY\to\{0,1\}$ range independently
over finite sets in the sense that every pair is legal. A prior may
correlate them arbitrarily. Alice and Bob have unlimited local computation,
free public coins and independent private coins. A bit protocol is a
binary tree whose next speaker and stopping decision are public given
the public seed and the prefix. The cost is the maximum number of bits
over \emph{all} inputs and tapes. For $R_\epsilon$ we minimize this cost
subject to Bob producing the required output with probability at least
$1-\epsilon$ on each input. For $f^N$ the inputs are arbitrary elements
of $\cX^N\times\cY^N$. Exposing independent private tapes to both players
and having each ignore the extra tape preserves communication and error.
We take care to keep private randomness private when charging information.

Let $X,Y$ have law $\lambda$, let $Z$ be the public seed independent of
the inputs, and let $\cT$ consist of all transmitted messages. Write
\begin{align*}
 \IC^\Int_\lambda(\Pi)
  &= I(X;\cT\mid Y,Z)+I(Y;\cT\mid X,Z),\\
 \IC_0(f)&=\inf_{\Pi\ \mathrm{exact}}\sup_\lambda\IC^\Int_\lambda(\Pi),
 &\rate(f)&=\limsup_{N\to\infty}R(f^N)/N .
\end{align*}
Exactness requires correctness with probability one at every pair,
including pairs of prior mass zero. Our protocols are finite and correct
on every tape. They give both players the answer. In particular their
bounds apply also if shared output is required throughout, since the
single-copy lower bounds only require Bob to answer. All logs are to
base two unless indicated. We use $[m]=\{1,\ldots,m\}$.

\begin{theorem}[Marked first differences]\label{thm:marked}
For every power of two $c\ge1024$ there are explicit finite integers
$n,T$ with $T=\max\{c,\ceil{\log(n+1)}\}$ and a finite total Boolean
function $f_c$ with a deterministic exact shared-output protocol $\Pi_c$.
Let $M$ be the largest number of its possible terminal transcripts with
either one of the two complete inputs fixed. Then
\begin{align}
 R(f_c)&\ge c\floor{T/48},\label{eq:marklow}\\
 \max\left\{\sup_\lambda\IC^\Int_\lambda(\Pi_c),\ \rate(f_c)\right\}
   &\le 2\log M\le 120T\log c .\label{eq:markhigh}
\end{align}
The rate is achievable with worst-input whole-vector error $o(1)$.
Consequently
\[
 \frac{\max\{\IC_0(f_c),\rate(f_c)\}}{R(f_c)}
    \le 11520\,\frac{\log c}{c}.
\]
\end{theorem}

\begin{theorem}[Private pivots]\label{thm:affine}
For every integer $d\ge1024$ put $m=d$, $r=d+1$,
$t=\floor{\sqrt{d/128}}$, $h=\ceil{\log m}$ and $F=4(d+1)^2$.
There is a finite total Boolean function $f_d^\aff$ and a single
exact shared-output protocol $\Pi_d^\aff$ such that
\begin{align}
 R(f_d^\aff)&\ge\frac{(t+1)r^2/8-d-5}{201}
       >\frac{d^{5/2}}{201\cdot16\sqrt{128}},\label{eq:afflow}\\
 \max\left\{\sup_\mu\IC^\Int_\mu(\Pi_d^\aff),\ \rate(f_d^\aff)\right\}
       &\le K_d\le23d^2,\label{eq:affhigh}\\
 K_d&=(2m+h)(2d+2)+2[2F+2(d+1)+20].\label{eq:kd}
\end{align}
Here too the rate is achievable with worst-input whole-vector error
$o(1)$. The ratio to $R(f_d^\aff)$ is $O(d^{-1/2})$.
\end{theorem}

\begin{corollary}\label{cor:main}
For each $\alpha>0$ there is a fixed finite total Boolean function $f$
with $\IC_0(f)<\alpha R(f)$ and a sequence of public-coin protocols for
$f^N$ of cost less than $\alpha NR(f)$ for all sufficiently large $N$
and worst-input whole-vector error tending to zero.
\end{corollary}
\begin{proof}
In Theorem~\ref{thm:marked}, $\floor{T/48}\ge T/96$ since $T\ge1024$.
Choose $c$ with $11520(\log c)/c<\alpha$. Fix the entire function,
including $n$ and $T$, before sending $N$ to infinity. The strict
slack absorbs the sublinear simulation overhead. Independently one can
choose $d$ in Theorem~\ref{thm:affine} with $K_d<\alpha R(f_d^\aff)$
and argue identically. The same exact protocol works for every prior
within each construction, so no interchange of extrema is needed.
\end{proof}

The ratio tends to zero along a family of fixed-task rates. No claim
of zero rate for a particular nonconstant task is intended. Both
families can be put on full binary cubes by encoding the local objects
injectively and decoding unused words to fixed legal local objects.
The original product embeds, and all upper bounds hold after local
decoding.

\subsection{Context and proof strategy}

The direct sum question has long been studied in connection with
circuit depth and amortized communication \cite{KRW,FKNN}.
Barak, Braverman, Chen and Rao \cite{BBCR} related direct sum to
interactive compression. Braverman and Rao \cite{BR} identified internal
information with amortized distributional communication for independent
copies under a per-instance error criterion. Braverman \cite{Bra}
developed prior-free interactive information complexity. In the present
question a single incorrect coordinate loses the entire block.

Ganor, Kol and Raz obtained separations for a game \cite{GKR14} and
for a Boolean problem under a specified law \cite{GKRbool}.
Rao and Sinha \cite{RS} gave a simpler distributional separation.
Completing a truth table outside the hard support preserves such a
distributional statement. A protocol on the completed table must still
handle all those additional inputs for the bounds here. The hidden
layers of Ganor, Kol and Raz \cite{GKRext} give a strong all-priors
separation for a search relation with multiple valid answers. The
choice of hidden levels to suit a short protocol has a precedent
there. Braverman and Minzer \cite{BM} obtain total-function results
involving external information and amortized zero-error communication
under a specified input law.

For global error, Suruga \cite[Theorem~2 and discussion after
Corollary~1]{SurA} bounded the worst-case rate in terms of zero-error
information, drew the consequence for search problems and asked whether
a total function exhibits such a separation. His subsequent
characterization \cite[Corollary~8.4]{SurB} identifies the fixed-error
limit with zero-error internal information for finite total relations.
A singleton output alphabet for Alice gives the Bob-only model.
Gao, Yao and Zhou \cite[Theorem~9.1 and Corollary~10.7]{GYZ} study
compression and logarithmic losses. Their example allows the task and
distribution to vary with the block length.

The companion paper \cite{Chen} disproved the \emph{uniform} inequality
$R(f^N)\ge\gamma NR(f)$ using tasks indexed by $k$ at $N=2^{4k}$.
Its separate information separation allows positive error. It also
proved a zero-error information obstruction for its first family,
and explicitly left \eqref{eq:question} open. Neither result there
supplies a separation of $\IC_0$ from $R$ for total Boolean functions.

We prove the single-copy lower bounds, the all-priors information upper
bounds and both whole-vector simulations directly. The cited results,
including \cite{RS,SurA,SurB,GYZ,Chen}, provide context only.
Sections~\ref{sec:scan}--\ref{sec:controls} use a long deterministic
conversation with few possible outcomes from either player's viewpoint.
The first-difference problem also plays a role in the compression
work of Bauer, Moran and Yehudayoff \cite{BMY}. Here each player has
a private list of candidate positions, and a common rank determines
where the next conversation takes place. The proof must account for
exceptional histories on which many levels become accessible at once.

Sections~\ref{sec:frames}--\ref{sec:rank} give an independent proof.
A long sequence of mostly free random bits generates a linear test
of disjointness. The positions of the forced bits are private.
To prove hardness we transfer a putative short protocol to ordinary
affine frames. The transfer preserves the acceptance probability of an
interactive protocol by controlling products of its two local leaf
responses. A rank argument then detects one singular coordinate.

\subsection{Elementary conventions}\label{sec:basic}

For a fixed seed and fixed private tapes, a transcript prefix imposes
separate conditions on the two local inputs, by intersecting the tests
at the nodes of each speaker. Thus the consistent pairs form a rectangle.
If an output is local, appending it makes it a leaf label at cost one
bit. A capped randomized tree on finite alphabets with finite output
sets is a mixture of finitely many deterministic behaviors. We may use
arbitrary such mixtures in lower bounds. All averages and norms below
use probability measures, with uniform measure on finite groups unless
specified otherwise.

For probability laws $p,q$ put
\[
 \TV(p,q)=\sum_x(p(x)-q(x))_+,\qquad
 D_2(p\|q)=\sum_x p(x)\log\frac{p(x)}{q(x)},\qquad z_+=\max\{z,0\}.
\]
Zero terms contribute zero and positive mass divided by zero gives
infinite divergence. Variation bounds the difference of expectations of
any $[0,1]$-valued test, by separating positive and negative parts.
Convexity of $u\log u$ gives nonnegative divergence and shows that
grouping atoms can only decrease it. Grouping on $p\ge q$ then gives
$\TV(p,q)^2\le D_2(p\|q)$, since binary divergence as a function of
its first parameter has second derivative at least $4/\ln 2$ and
vanishing value and derivative at equality. Endpoints follow by limits.

We use $H(A\mid B)=\E[-\log p(A\mid B)]$ and
$I(A;C\mid B)=H(A\mid B)-H(A\mid B,C)$. Expanding the difference
gives the expected divergence of posterior from prior. Factoring joint
probabilities proves the chain rules, so conditioning reduces entropy
on average. Comparison with the uniform law bounds entropy by log
support size. In particular, for $A=(A_i)_i$ with conditionally
independent coordinates given $B$,
\begin{equation}\label{eq:entryinfo}
 \sum_i I(A_i;C\mid B)\le I(A;C\mid B)\le H(C\mid B).
\end{equation}
Indeed the prior entropy is additive and the posterior entropy is at
most the sum of its coordinate entropies.

\section{A deterministic scan with few local transcripts}\label{sec:scan}

Fix a power of two $c\ge1024$ throughout the first construction. Put
\begin{equation}\label{eq:params}
 \begin{gathered}
 m=c^{40},\qquad B=L=c^8,\qquad \delta=c^{-2},\\
 C_*=c+2+2L\ceil{\log(m+1)} .
 \end{gathered}
\end{equation}
We shall specify $n$ in Section~\ref{sec:ranklist}, independently of
the recursion depth, and then set $T=\max\{c,\ceil{\log(n+1)}\}$.

At a root Alice has an increasing list $A_1<\cdots<A_m$ in $[n]$,
a string $X\in\{0,1\}^n$ and a digit $a\in[B]$. Bob has $(D,Y,b)$
of the same types. The strings $X,Y$ here are just parts of the local
inputs. At remaining depth $d>0$ each player has a root and an array
indexed by $[m]\times[B]$ of that player's inputs at depth $d-1$.
At depth zero Alice has a bit and Bob has a singleton input.

The value at depth zero is Alice's bit. At positive depth let $i$ be
the first position at which $X,Y$ differ. Return zero if the strings
agree or if no $j$ satisfies $A_j=D_j=i$. In the remaining case the
value is that of the two children
\[
                 \text{Alice }(j,b),\qquad \text{Bob }(j,a).
\]
The opposite digit is essential. These rules specify a single answer
on the full Cartesian product at each depth. Take $f_c$ at depth $T$.

\paragraph{Protocol.}
Alice sends the string bits in order, with Bob returning a mismatch
flag after each bit. They stop the scan at the first mismatch or at
exhaustion. On exhaustion without a mismatch they return zero. At a
mismatch each sends its rank in the local list, using zero for absence.
Only equal positive ranks continue. In that case they exchange $a,b$
and recurse on the indicated children. Any rejection ends the whole
computation. At depth zero Alice sends her bit. Fixed-width codes
suffice. Every reachable leaf is monochromatic by exactness and the
rectangle property. In particular, crossing two pairs at a continuing
transcript preserves the common rank test.

\paragraph{Local count.}
Fix either player's complete input. The mismatch position fixes the
comparison transcript, since preceding bits agree and the differing
bit is binary. A continuing step has at most $m$ possible marked
positions and $B$ possible opposite digits. The next local input is
then determined. A rejecting step offers at most $(n+1)(m+1)$
possibilities, counting equality and the other rank. It occurs at
most once. Depth zero offers at most two transcripts. With $p=mB$
and $D_0=(n+1)(m+1)$ this gives
\begin{align}
 M&\le 2p^T+D_0\sum_{k=0}^{T-1}p^k\le4D_0p^T,\label{eq:localcount}\\
 \log M&\le48T\log c+T+40\log c+3\le60T\log c.\nonumber
\end{align}
Here $p\ge2$, $T\ge1024$ and $\log c\ge10$. For a deterministic
protocol the internal cost is the sum of the two conditional transcript
entropies given the respective complete inputs. Each is at most
$\log M$ irrespective of the prior, even when the prior gives full
weight to the longest paths.

\subsection{A direct simulation from the local count}\label{sec:hash}

Consider any fixed finite deterministic shared-answer tree with local
count at most $M$. Replace each bit depth by an Alice slot and a Bob
slot, choosing the active speaker from the prefix at the start of
that depth. The other slot is dummy, even if the speaker has since
changed. Pad terminated paths with dummies. Use at least one slot
and let $D$ be the number of directed slots. This encoding preserves
the terminal transcript counts.

With a local input $x$ fixed, use the uniform law on its $m_x$
possible padded terminal paths to predict incoming bits conditional
on the prefix. Outgoing bits are forced. Along any true path the
incoming probabilities multiply to $1/m_x$, by cancellation of
successive ratios of path counts. Apply this separately to both
receivers in each of $N$ copies. At a slot the sender has an $N$-bit
word $z$, and the receiver uses the product prediction $Q$.
On the ideal execution the sum of $-\log Q(z)$ over all slots is
at most $2N\log M$. The product predictions are coding choices,
valid for every fixed input vector.

Set $s=\ceil{\sqrt N}$ and $h=\ceil{\log(12D(N+1))}$. Test multiples
of $s$ in $[0,N)$ starting at zero, and then $N$ once. At threshold
$u<N$ the receiver lists words of mass at least $2^{-u}$, and at $N$
lists all words, including words of probability zero. Use a fresh
uniform public function from words to $N+h$ bits for this slot.
The sender extends the transmitted hash prefix to $u+h$ bits and
the receiver returns one stop flag, accepting the first matching
candidate in a fixed order whenever there is one.

Each list has size at most $2^u$. Conditional on the ideal inputs to
this slot, a wrong candidate collides with probability $2^{-u-h}$.
Take a union bound over the ideal lists at \emph{all} potential tests,
including thresholds at which the true word is still absent. The first
wrong decoding would be one of these collisions. The total probability
is at most $D(N+1)2^{-h}\le1/12$. Independence between thresholds
is unnecessary.

Without any such collision the sender spends at most
$-\log Q(z)+s+h$ bits, including when $-\log Q(z)>N$, and the flags
cost at most $\ceil{N/s}+1$. Impose the public cap
\begin{equation}\label{eq:detcap}
 \ceil{2N\log M}+D\bigl(s+h+\ceil{N/s}+1\bigr).
\end{equation}
On impossible local histories send default bits or use a uniform
prediction. The schedule, thresholds and flags still frame the messages.
Abort before the next unaffordable transmission and use a fixed output.
Overflow thus adds no error to the collision bound. Both players
recover the whole vector with probability at least $11/12$.
Increasing $h$ by $\ceil{\log(N+1)}$ reduces the error bound to
$1/(12(N+1))$. In either case the excess in \eqref{eq:detcap} over
$2N\log M$ is $O_D(\sqrt N)$ for this fixed tree. This proves
\eqref{eq:markhigh} from \eqref{eq:localcount}.

\section{Concealing the rank of the first difference}\label{sec:ranklist}

\begin{lemma}[A common hard law]\label{lem:list}
There are a finite $n$ and a distribution $\nu$ of $(A,X),(D,Y)$
under which the first difference is always $A_J=D_J$ for a unique
$J\in[m]$. Every protocol of at most $C_*$ bits whose public transcript
specifies a list of at most $2L$ ranks has probability at most $c^{-8}$
of listing $J$. This holds for randomized protocols.
\end{lemma}

\begin{proof}
We prove the more general success bound
\begin{equation}\label{eq:list}
                k/m+8\sqrt{C/m}+\varepsilon
\end{equation}
for any nonnegative integer cap $C$, list limit $k$ and
$\varepsilon>0$, allowing $n$ to depend on these and $m$.
First fix a mixture of trees and construct a law defeating the
mixture. The bound on $n$ will be uniform over mixtures. We then
obtain one law against all trees by a finite convexity argument.

\subsection*{A homogeneous set of positions}

Expose all tapes as a seed $r$, pad to $C$ bits, and fix a transmitted
word $h$. Its indicator factors as $F_A(r,X)G_D(r,Y)$ by the
rectangle property. We suppress $h$ in these functions. On a uniform
string independent of $r$, let $P_u$ average over bits strictly after
$u$, retaining $r$. Norms average over the seed and the string. For
every $h$ use both original tests $F_A,G_D$ and the additional tests
\[
 V_{A,j,s}=P_s\big[(P_sF_A-P_{A_j}F_A)_+\big],
 \qquad s<A_j,\quad s\notin\{A_1,\ldots,A_m\},
\]
together with $V_{D,j,s}$ defined using $G_D$. The original tests
are indexed by the $m$ markers, the additional ones also by $s$.
All take values in $[0,1]$.

For any fixed size $q$ and $\kappa>0$, sufficiently large finite $n$
guarantees a set $H\subset[n]$ of size $q$ with the following property.
For each of these tests $W$ with indices in $H$, if $u<v$ in $H$
are in the same open gap between its indices, including the outer gaps,
then
\begin{equation}\label{eq:gap}
                  \|P_vW-P_uW\|_2\le\kappa .
\end{equation}
Color increasing tuples of sizes $m+1,m+2$ by the vectors of values
$\floor{\|P_u W\|_2^2/\kappa^2}$ over the applicable tests and
order types. The entries range over sides, words, the query slot,
and for the extra tests the cutoff slot and rank. Use a dummy value
for invalid assignments. Thus for each tuple size the number of
colors is bounded respectively by
\[
 A_1=(2+\floor{\kappa^{-2}})^{2^{C+1}(m+1)},\qquad
 A_2=(2+\floor{\kappa^{-2}})^{2^{C+1}(m+2)(m+1)m}.
\]
Each scalar integrates over the \emph{entire} seed law before rounding.
The number of seeds does not enter the bound. After making both
colorings homogeneous, replacing $u$ by $v$ preserves every relevant
slot. Orthogonality gives
$\|P_vW-P_uW\|_2^2=\|P_vW\|_2^2-\|P_uW\|_2^2$, proving
\eqref{eq:gap}.

Here is an explicit recursion for the finite Ramsey bound used above.
Let $\mathcal R(p,A,q)$ suffice for a homogeneous $q$-set with $A$
colors of $p$-subsets. Take $\mathcal R(1,A,q)=A(q-1)+1$.
For $p>1$ put $s_*=\mathcal R(p-1,A,q)+1$, set $b_{s_*}=0$ and
compute backwards
\[
 b_{i-1}=1+A^{\binom{i-1}{p-2}}b_i
 \qquad(i=s_*,\ldots,1).
\]
Take $\mathcal R(p,A,q)=b_0$. At step $i$ select the least remaining
point and thin the tail according to the colors obtained by extending
each newly completed $(p-1)$-tuple by one tail point. Pigeonholing
retains at least $b_i$ points. The induced coloring on $(p-1)$-tuples
of the first $s_*-1$ points is well defined since a final extension
point exists. Induction yields the desired set.

Take $K=\ceil{2m/\varepsilon}$ (at least one),
$q=1+4mK$ and $\kappa=\varepsilon/(6(2m+2)2^C)$. For definiteness set
\[
    n=\mathcal R(m+1,A_1,\mathcal R(m+2,A_2,q)).
\]
The second restriction preserves the first homogeneity. Write
$H_0<\cdots<H_{4mK}$ for the chosen points. Put $u_0=H_0$ and use
$H_{4i}$, $1\le i\le mK$, as possible times, in $m$ consecutive
groups of $K$. The cutoff of $t=H_{4i}$ is $s(t)=H_{4i-1}$.
The spare $H_{4i+1}$ after any earlier marker is available as a
separator. A cutoff is never a possible marker.

\subsection*{Three experiments}

In each experiment choose $J$ uniformly in $[m]$, independently of
the seed and a uniform shared prefix $U=X_{\le u_0}=Y_{\le u_0}$.
The prefix is independent of the markers.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\arabic{enumi})}}
\setcounter{enumi}{-1}
\item Choose each marker uniformly in its group, independently across
ranks and players. All string bits after $u_0$ are independent and fair.
\item Tie the two markers of rank $J$ at one uniform time $t$ in its
group. The tails after $u_0$ remain independent and uniform.
\item Keep the tied marker law. Use a uniform shared prefix before
$t$, opposite fair bits at $t$, and independent uniform suffixes
thereafter. Now the first difference has precisely the required rank.
\end{enumerate}
Denote the transmitted bits by $\cT$, and use subscripts $0,1,2$
on laws and expectations for these experiments.

\subsection*{The cost of tying markers}

The laws in experiments 0 and 1 of $(r,U,J,\cT,A)$ are within
$2\sqrt{C/m}$ in total variation, as are the corresponding laws with
$D$ in place of $A$. Indeed, in experiment 0 conditioning on
$(r,U,h)$ preserves independence between the local inputs by the
rectangle property. Let $p_j,q_j$ be the two rank-$j$ marker
posteriors there and $w_j$ the uniform law on that group. Conditional
on $J=j$ the change of the full density is multiplication by
$K\ind_{\{A_j=D_j\}}$. On the joint observation retaining $A$ the
likelihood ratio is $Kq_j(A_j)$. This already includes the effect on
the probability of $h$. Its mean negative deviation at the history is
\[
 \sum_z p_j(z)(1-Kq_j(z))_+
 \le \TV(p_j,w_j)+\TV(q_j,w_j),
\]
by replacing $p_j$ by $w_j$ in a $[0,1]$-valued test. In experiment 0,
$J$ is independent of the history. The average of each term over
histories and ranks is at most $\sqrt{C/m}$ by the variation bound,
Cauchy--Schwarz and
\[
 \sum_j I_0(A_j;\cT\mid r,U)
 \le I_0(A;\cT\mid r,U)\le C
\]
from \eqref{eq:entryinfo}, or its counterpart for $D$. This proves
the assertion on both sides. Since the list is determined by $(r,h)$,
its success in experiment 0 is at most $k/m$, hence in experiment 1
at most $k/m+2\sqrt{C/m}$.

\subsection*{Sharing the prefix and flipping one bit}

Fix $j,A,D$ with a common time $t$ at $j$ and no other tied markers.
Write $s=s(t)$. For any $0\le\psi(r)\le1$, allowed to depend also on
the fixed $h,j,A,D$, and any of the pairs
\[
 (W,Z)=(F_A,G_D),\quad(V_{A,j,s},G_D),\quad(F_A,V_{D,j,s}),
\]
we have, on one common uniform string,
\begin{equation}\label{eq:weighted}
 \left|\E[\psi(P_sW)(P_sZ)]-
             \E[\psi(P_{u_0}W)(P_{u_0}Z)]\right|
       \le (2m+2)\kappa .
\end{equation}
Partition $[u_0,s]$ at the spare separator after each of the $2(j-1)$
earlier markers. Every nonfinal closed interval contains one marker
of one side. The last contains none, and $s$ is an index of at most
one test. Thus in each interval $[u,v]$ the endpoints lie in the
same open gap for at least one side. Conditional orthogonality given
$r$ makes the increment of the weighted inner product equal to
\[
      \E[\psi(P_vW-P_uW)(P_vZ-P_uZ)].
\]
Its magnitude is bounded by the product of the unweighted increment
norms. One is at most $\kappa$ by \eqref{eq:gap}, the other at most
one. Summing proves \eqref{eq:weighted}. Retaining the seed matters.
For instance, for independent fair $X,Y,r$ the pair $(X,Y\oplus r)$
has unchanged law when $Y$ is replaced by $1-X$, while the probability
that its XOR equals $r$ falls by $1/2$.

In experiment 2 condition on $r$ and the common string through $s$.
The segment through $t$ on each side is marginally uniform even
with the flip. Given both strings through $t$, the suffixes are
independent, so the conditional leaf probability is $zw$ for
$z=P_tF_A(X)$, $w=P_tG_D(Y)$, with $r$ implicit. Put
$a=P_sF_A$, $b=P_sG_D$. For nonnegative $a,b,z,w$,
\[
 zw\ge(a-(a-z)_+)(b-(b-w)_+)
       \ge ab-b(a-z)_+-a(b-w)_+ .
\]
The two deficits have conditional means $V_{A,j,s},V_{D,j,s}$.
Apply \eqref{eq:weighted} to each of the three terms and abbreviate
$F^0=P_{u_0}F_A$, $G^0=P_{u_0}G_D$, $V_A^0=P_{u_0}V_{A,j,s}$,
and similarly $V_D^0$. For the fixed markers this gives
\begin{equation}\label{eq:flip}
 \E_2[\psi\ind_{\{\cT=h\}}\mid j,A,D]\ge
 \E[\psi(F^0G^0-V_A^0G^0-F^0V_D^0)]-3(2m+2)\kappa .
\end{equation}

Choose $\psi$ to indicate that the list at $(r,h)$ omits $j$.
The leading term in \eqref{eq:flip} gives failure together with $h$
in experiment 1. Drop $\psi$ only from the two subtracted nonnegative
terms. Sum over all leaves for this marker pair, then average over
markers and ranks. The accumulated error is at most
$3(2m+2)2^C\kappa\le\varepsilon/2$. Cases with another tied marker
cost at most $m/K\le\varepsilon/2$ in total failure probability,
charged once after summation. Extend the nonnegative losses to
\emph{all} marker pairs.

The resulting losses are bounded by the experiment 1 expectations,
at the realized transcript, of $V_A^0/F^0$ and $V_D^0/G^0$. These
ratios are in $[0,1]$, with zero used at a zero denominator, since
$V_A^0\le F^0$ and $V_D^0\le G^0$. Each is local given $r,U,J,h$,
using $s(A_J)$ or $s(D_J)$ respectively even on untied inputs.
The variation estimate for tying thus bounds each expectation by its
experiment 0 counterpart plus $2\sqrt{C/m}$.

In experiment 0, conditional on $A,r,U,h$ at a positive history,
Alice's tail density relative to uniform is $F_A/F^0$. For a fixed
$j$, take $t=A_j$, $s=s(t)$ and write $p=P_sF_A$, $q'=P_tF_A$.
The prefix through $s$ has density $p/F^0$ and the next segment
given that prefix has density $q'/p$. Thus its variation from uniform,
averaged over posterior prefixes, is
\[
 \E_{\rm unif}\left[\frac{p}{F^0}(1-q'/p)_+\ \middle|\ U,r\right]
       =\frac{\E_{\rm unif}[(p-q')_+\mid U,r]}{F^0}
       =\frac{V_A^0}{F^0}.
\]
Prefixes with $p=0$ have zero contribution. The intervals
$(s(A_j),A_j]$ are disjoint once $A$ is fixed, and their segment
priors given preceding bits are uniform. The variation bound and
the chain rule therefore give
\[
 \left(\E_0[V_A^0/F^0]\right)^2
 \le \frac1m\sum_j I_0(X_{s(A_j)+1:A_j};\cT\mid A,r,X_{\le s(A_j)})
 \le \frac1m I_0(X;\cT\mid A,r)\le C/m.
\]
The skipped bits contribute nonnegative chain terms. Bob has the same
bound. The two losses and their transfers cost at most $6\sqrt{C/m}$.
Including extra ties, rounding and the original tying cost proves
\eqref{eq:list} for the chosen mixture.

\subsection*{One law for every protocol}

For each valid input let $v$ be its vector of successes indexed by
the deterministic capped trees with leaf lists. There are finitely
many of both. Let $\beta$ be the bound in \eqref{eq:list}. If the
compact convex hull of the $v$'s misses the orthant $x_i\le\beta$,
choose a nearest pair $y,z$ with $y$ in the hull and
$z_i=\min\{y_i,\beta\}$. The nonzero vector $w=y-z$ is nonnegative.
Differentiating squared distance on the segment from $y$ to any $v$
gives
\[
 w\cdot v\ge w\cdot y>w\cdot z=\beta\sum_i w_i .
\]
Normalizing $w$ gives a mixture beating $\beta$ on every valid input,
contrary to experiment 2. A point in the intersection supplies the
desired law, also against randomized trees by averaging.

Use $C=C_*$, $k=2L$ and $\varepsilon=c^{-10}$. For $c=2^e$,
$\ceil{\log(m+1)}=40e+1$, so $C_*/c^8\le80c+3\le c^2$.
Then \eqref{eq:list} is at most
$2c^{-32}+8c^{-15}+c^{-10}\le c^{-8}$, proving the lemma.
\end{proof}

\section{A recursive law and a decomposition of its posteriors}\label{sec:post}

At depth zero use the law $\mu_0$ of Alice's fair bit. At depth
$d>0$ draw the two marker lists and strings from the now fixed law
$\nu$ and the two digits independently uniformly from $[B]$.
Write $\rho=(A,X,a)$, $\sigma=(D,Y,b)$ and
$i=(J,b)$, $\ell=(J,a)$ for the two active indices. Draw the pair of
active children with joint law $\mu_{d-1}$. Every other local entry is
independent of that pair and of every other inactive entry, with the
appropriate marginal of $\mu_{d-1}$. This defines $\mu_d$.

Conditional on both roots, each array separately is a product of
child marginals whose law is independent of the roots. Conditional
on just one local root, each address on that side has selection
probability at most $1/B$ by the opposite digit. Finally the answer
is the active pair's answer and is fair by induction. These statements
allow the active indices to differ.

\subsection{Keeping the discarded data}

Fix a deterministic protocol and a prefix. During the analysis we
condition on earlier roots on the active path and decompose nonnegative
measures into sums. At remaining depth $d$, write $u,v$ for the entire
current local inputs. A component has an unnormalized marginal
\begin{equation}\label{eq:component}
                     f(u)g(v)\,d\mu_d(u,v),\qquad f,g\ge0 ,
\end{equation}
possibly multiplied by a scalar. Here and below $f,g$ used as factors
are densities. Conditional on $u,v$ the earlier data have independent
local laws $K_u(de_A)$, $L_v(de_B)$ within the component. Initially
$f=g=1$ and there are no earlier data.

A fixed continuation $h$ imposes separate tests on $(u,e_A)$ and
$(v,e_B)$. Integrating the indicators against the local kernels gives
likelihoods $\alpha_h(u),\beta_h(v)$ in $[0,1]$. Multiply the factors
by these and normalize the two restricted kernels separately. Use
arbitrary local completions at zero masses and extend the continuation
to a common legal capped tree on inconsistent histories. For a complete
block of continuations this gives $\sum_h\alpha_h(u)\beta_h(v)=1$
on every pair, including pairs outside the support.

To remove a level fix the two roots. Regard $f$ at its root as a
function of Alice's product array $W$ and write
\[
      \bar f=\E f,\qquad f_k(w)=\E[f\mid W_k=w]
\]
in this product law, and define $\bar g,g_k$ similarly on Bob's side.
Integrating out the inactive entries gives exactly
$f_i(u')g_\ell(v')\,d\mu_{d-1}(u',v')$ times the original root law.
For example, with $w_-$ denoting Alice's inactive entries, her new
kernel at $u'$ is
\[
 \frac{f(\rho,u',w_-)}{f_i(u')}\,
     \mu^A_{\rm inactive}(dw_-)\,K_{(\rho,u',w_-)}(de_A)
\]
on positive denominators. The independence of the two inactive
products conditional on the active pair gives the claimed factorization.
A further split of the marginal into nonnegative summands can reuse
these same kernels in every summand. This proves the representation
inductively, including for later adaptive communication. The fixed
ancestors and the component indices are analytical data. The actual
protocol need never transmit them.

\subsection{The invariant and the tagged split}\label{sec:tag}

For a component ready to start a communication block we require
\begin{align}
 &0\le f,g\le2,\qquad \E(1-f)_+\le\delta,\quad
                  \E(1-g)_+\le\delta,\label{eq:deficit}\\
 &\E f\le1,\qquad \E g\le1 .\label{eq:means}
\end{align}
Single-side expectations use the corresponding marginal of $\mu_d$.
These conditions hold initially. Let $Z=\E_{\mu_d}fg$ before
normalizing. The product inequality used for \eqref{eq:flip} gives
$Z\ge1-2\delta$. By \eqref{eq:means} each expected positive excess
is at most its deficit. Hence
\[
 \E(fg-1)_+\le2\E(f-1)_++\E(g-1)_+\le3\delta,
 \qquad Z\le1+3\delta .
\]
Any fixed guess for the balanced answer therefore has success at most
\begin{equation}\label{eq:guess}
                   \frac{1/2+3\delta}{1-2\delta}
\end{equation}
in the normalized component. Independence of the factors is unnecessary.

For an \emph{arbitrary} component \eqref{eq:component} at positive
depth fix the roots as above. Call coordinate $k$ bad for $f$ if
$\bar f>0$ and $\E(\bar f-f_k)_+>\delta\bar f$. Put $f_k^*=0$
for a bad coordinate and $f_k^*=\min(f_k,2\bar f)$ otherwise.
Define $g_k^*$ symmetrically. Split the child density as
\begin{equation}\label{eq:split}
 f_i g_\ell =
 \underbrace{f_i^* g_\ell^*}_{\text{first term}}
   +\underbrace{(f_i-f_i^*)g_\ell+f_i^*(g_\ell-g_\ell^*)}_{\text{two residual terms}} .
\end{equation}
Skip zero masses. In the first term transfer $\bar f\bar g$ to the
scalar, leaving factors $f_i^*/\bar f,g_\ell^*/\bar g$.
Clipping preserves the deficits below the mean and only decreases the
means, so these factors satisfy \eqref{eq:deficit} and \eqref{eq:means}.
When both coordinates are nonbad, this term has mass at least
$(1-2\delta)\bar f\bar g$ even for the correlated child.

\paragraph{Stopping rule.}
Apply \eqref{eq:split} once after each block at positive depth.
At every split, tag \emph{only the first term} as ready for the next
block if depth remains. Iterate on \emph{both} residual terms whenever
their depth is positive, even if their factors happen to satisfy
\eqref{eq:deficit}. At depth zero stop on every term and count all
its mass as potentially successful. Tags belong to summands, whose
supports may overlap.

\paragraph{Why a deficit test alone fails.}
At remaining depth at least two, choose a possible Alice address $i_0$
and let $H$ indicate that the Alice digit at that child is in the lower
half of $[B]$. This bit is fair and independent of the current roots.
Set
\[
 f_0=1+(\ind_{\{a=1\}}-\ind_{\{a=2\}})H,\qquad g_0=1.
\]
Both means equal one and Alice's deficit is $1/(2B)<\delta$.
These factors can arise from a deterministic block one level earlier.
Fix a possible address $k_0$ there. For the child $u$ at that address,
Alice accepts with conditional probability $f_0(u)/2$, using the fair
lower-half test on a distinct child's digit when $f_0(u)=1$.
She sends the flag and pads the block. On acceptance and selection of
$k_0$, the other digit is inactive. The projected factor $f_0/2$
has mean $1/2$, is nonbad and is unchanged by clipping. Scaling the
first summand gives the displayed factors.

Now take a dummy block and roots with $a=1$ and active Alice address
$i_0$, a positive-probability event. Then $f_{i_0}=1+H$,
$\bar f=3/2$ and $\E(\bar f-f_{i_0})_+=1/4>3\delta/2$.
All mass is residual. The factors $(1+H,1)$ have zero deficits in
\eqref{eq:deficit}, yet $Z=3/2>1+3\delta$ and the balanced statistic
$H$ now has probability $2/3$ of being one. This witness concerns
the inference for balanced statistics, without identifying $H$ with
the final answer. The tagged rule keeps descending in this case.

\subsection{Contraction for arbitrary residual components}

\begin{lemma}\label{lem:contract}
Give \eqref{eq:component} size $\|f\|_2\|g\|_2$ in the separate
marginals, multiplied by its scalar. Its mass is at most its size.
After a split the sum of sizes of the two residual terms, including
root averaging, is at most the original size times
\begin{equation}\label{eq:theta}
        \theta=\frac{2(1+1/(2\delta))}{\sqrt B}\le\frac14 .
\end{equation}
\end{lemma}

\begin{proof}
The mass bound is Cauchy--Schwarz under the joint law. At a fixed
local root the centered one-coordinate projections $f_k-\bar f$
are pairwise orthogonal by independence. Each is the projection of
$f-\bar f$ onto the centered functions of its coordinate. Subtracting
their sum and expanding the squared norm gives
\[
             \sum_k\|f_k-\bar f\|_2^2\le\E(f-\bar f)^2 .
\]
On a nonbad coordinate the norm removed by clipping is bounded by
$\|f_k-\bar f\|_2$. On a bad coordinate,
$2\delta\bar f<\|f_k-\bar f\|_1\le\|f_k-\bar f\|_2$, so the removed
norm is at most $(1+1/(2\delta))\|f_k-\bar f\|_2$.
Averaging over roots and using the $1/B$ bound conditional on Alice's
root yields
\[
       \E_{\rho,\sigma}\|f_i-f_i^*\|_2^2
         \le (1+1/(2\delta))^2\|f\|_2^2/B .
\]
At fixed Bob root the projection norm squared for \emph{each}
coordinate is bounded by the local second moment of $g$ by Jensen,
so $\E_{\rho,\sigma}\|g_\ell\|_2^2\le\|g\|_2^2$ even for the selected
coordinate. Apply Cauchy--Schwarz over root pairs to the second term
of \eqref{eq:split}, and the symmetric calculation with
$f_i^*\le f_i$ to the third term. Summing gives \eqref{eq:theta}
by $B=c^8$, $\delta=c^{-2}$. No lower bound on the component's mass
was used.
\end{proof}

\section{How many levels can a short conversation process?}\label{sec:block}

Start a $c$-bit block on any positive-depth ready component, with
factors $f_0,g_0$ and mass $Z$ before normalization. For each block
word $h$ put $f=f_0\alpha_h$, $g=g_0\beta_h$. We first show that most
mass leaves the residual terms immediately. We then bound the cost
of the exceptional histories using Lemma~\ref{lem:contract}.

\begin{lemma}\label{lem:first}
The sum of the residual masses after the first split, divided by $Z$,
is at most $16\delta$.
\end{lemma}

\begin{proof}
Use the actual root law and replace the arrays by fully independent
arrays, including the selected pair. Under this auxiliary experiment,
at fixed roots and word $h$ the unnormalized weight is $\bar f\bar g$.
Summing over $h$ and averaging over the roots gives
$\E_{\rm ind}f_0g_0\ge1-2\delta$, since the separate marginals are
unchanged and the completed likelihood products sum to one.

We estimate the independent weight on which $i$ or $\ell$ is bad.
On the inputs of Lemma~\ref{lem:list}, locally sample the digits and
independent arrays. Each player sends an acceptance flag with local
probability $f_0/2$ or $g_0/2$. On joint acceptance sample the earlier
data using the respective local kernels and run the block. On rejection
use dummy bits. Given both roots, the probability of joint acceptance
and word $h$ is $\bar f\bar g/4$. Indeed the corresponding density
relative to the two product arrays is $f(W)g(V)/4$, where $V$ denotes
Bob's array. At positive probability the resulting marginal density
of Alice's coordinate $k$ is $f_k/\bar f$. Its variation from its
original law equals $\E(\bar f-f_k)_+/\bar f$.

Each player can calculate its bad coordinates. Earlier roots, the
prefix, the starting factors and the conditional kernels are fixed
before this auxiliary game. For every hypothetical local array Alice
can integrate her consistency indicator at $h$ against her kernel,
then compute all projections at her own root. She needs neither
Bob's current root nor $J$ nor the active index. Bob can do the same.
Use empty lists on zero local mass.

Let $M'$ contain only the two flags and the padded $c$ bits. In this
calculation keep the local sampling tapes hidden and exclude the
subsequent lists. At fixed roots the entries of $W$ were initially
independent. Thus
\[
 \sum_k I_{\rm ind}(W_k;M'\mid\rho,\sigma)
      \le H(M'\mid\rho,\sigma)\le c+2 .
\]
Each bad coordinate on an accepting history costs more than
$\delta^2$ in posterior divergence. Summing gives
\[
 \E_{\rm ind}\big[\ind_{\{\text{both accept}\}}\,
            \#\{\text{bad Alice coordinates}\}\big]\le(c+2)/\delta^2
\]
and similarly for Bob.

On joint acceptance each side sends the ranks of its bad coordinates,
sending the empty list if their \emph{number of coordinates} exceeds
$L$. Use $L$ rank slots with zero padding on each side. Without
overflow a bad selection puts $J$ on the public union list. The cost
is at most $C_*$ and the union size at most $2L$. At this point
we may expose tapes to regard the auxiliary game as a mixture of
trees, with all extra information ignored. Lemma~\ref{lem:list}
and the two Markov bounds imply that the independent weight of
bad selections is at most
\begin{equation}\label{eq:bad}
 \eta=4\left(c^{-8}+\frac{2(c+2)}{\delta^2 L}\right)\le\delta .
\end{equation}
The factor four reverses the two acceptance denominators, with no
conditioning on acceptance. In fact $\eta/\delta=4c^{-6}+8/c+16/c^2$.

For the actual correlated child, on every nonbad selection the first
term retains mass at least $(1-2\delta)\bar f\bar g$. Thus the total
retained mass is at least $(1-2\delta)(1-2\delta-\eta)$.
Subtracting from the actual total $Z$ and dividing by $Z$ bounds
the residual fraction by
\[
 \frac{1+3\delta-(1-2\delta)(1-3\delta)}{1-2\delta}
    =\frac{8\delta-6\delta^2}{1-2\delta}\le16\delta .
\]
This transfer uses a lower bound on retained mass. Two perfectly
coupled rare events of marginal mass $p$ can have joint mass $p$
even when the independent weight is only $p^2$.
\end{proof}

\begin{lemma}[Tagged stopping time]\label{lem:drift}
After the block, split once. At each split extract $\bar f\bar g$
in the first term, discard zero masses and, at positive remaining
depth, pass only that first term to the next communication block.
Split both other terms again at every positive depth, regardless of
\eqref{eq:deficit}. At depth zero stop every term. The mean number
$S$ of levels removed by this rule is at most four.
\end{lemma}

\begin{proof}
At the end of the block, before removing levels, each factor has norm
at most two, since the likelihoods are at most one. There are at most
$2^c$ block words. The sum of their sizes divided by $Z$ is at most
$4\cdot2^c/(1-2\delta)$. All ancestor scalars and newly fixed root
probabilities enter the sums once. The first term leaves the residual
pool and the two others decompose exactly the remaining mass.
Consequently that mass never increases. The sum of sizes contracts
at each split by Lemma~\ref{lem:contract}. For $1\le r<d$ the event
$S>r$ requires membership in the residual pool after $r$ splits,
and for $r\ge d$ it is empty. With Lemma~\ref{lem:first} this gives
\begin{equation}\label{eq:tail}
 \Pr[S>r]\le\min\left\{16\delta,
             \frac{4\cdot2^c}{1-2\delta}\theta^r\right\}
             \qquad(r\ge1).
\end{equation}
Use one for the initial tail probability, the first bound up to $c$
and the geometric bound thereafter. Then
\[
 \E S\le 1+16c\delta+
 \frac{4\cdot 2^c}{1-2\delta}\frac{(1/4)^{c+1}}{1-1/4}
 =1+\frac{16}{c}+\frac{4}{3(1-2/c^2)2^c}<4 .
\]
This includes short subtrees and arbitrarily large jumps.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:marked}]
Consider a deterministic protocol of cap at most $c\floor{T/48}-1$
under $\mu_T$. Append Bob's proposed answer and pad to
$\floor{T/48}$ blocks. Apply Lemma~\ref{lem:drift} conditionally
to every surviving component. Components at depth zero have all
future increments zero and are granted success for free. The
representation of Section~\ref{sec:post} preserves the true law of
later communication. By total expectation the expected number of
levels removed is at most $4\floor{T/48}$, with no assumption of
independent jumps. Markov's inequality bounds terminal probability
by $1/12$.

On surviving components the transcript fixes the guess. Every consumed
root was valid, so the correct bit is the answer on the remaining
subtree, reweighted by ready factors. By \eqref{eq:guess} the total
success probability is at most
\[
             \frac1{12}+\frac{1/2+3\delta}{1-2\delta}<\frac23 ,
\]
where the strict inequality is equivalent to $50\delta<1$.
Fixing and then averaging all tapes gives the same bound for
randomized protocols under this one law. Integrality of the cap proves
\eqref{eq:marklow}. Section~\ref{sec:scan} proved the upper bounds.
\end{proof}

\section{What the deterministic example rules out}\label{sec:controls}

Suppose absolute $a,b\ge0$ sufficed to compute the answer of every
exact shared-answer protocol of worst-prior internal information $I$
with worst-input error $1/3$ at depth at most $aI+b$. For a Bob-only
exact protocol, appending Bob's answer costs at most one extra bit of
internal information. If every column is constant then Bob needs no
communication. Otherwise put equal mass on two inputs of opposite
answer in one column. At fixed Bob input and public seed, the transcript
determines the correct bit almost surely. Indeed, conditional on a
transcript, the independent tapes are restricted by separate tests,
so Bob's conditional tape law is independent of Alice's input. Exactness
precludes two different answers there. The resulting information is
at least one. Taking protocols arbitrarily near the infimum would give
$R(f)\le(2a+b)\IC_0(f)$ and, with the rate characterization of
\cite{SurB}, a positive answer to \eqref{eq:question}.
Theorem~\ref{thm:marked} already contradicts the proposed compression
directly on deterministic shared-answer trees.

\begin{proposition}\label{prop:controls}
For a deterministic tree let $M$ denote its maximum local transcript
count, $P$ the number of reachable terminal transcripts, and $I$ its
worst-prior internal cost. Then
\[
 \log M\le I\le2\log M,\qquad
 \sup_\lambda I_\lambda(X,Y;\cT)=\log P .
\]
A tree with public leaf labels can be evaluated deterministically
in at most $2\ceil{\log_{3/2}P}$ bits. A deterministic shared-answer
tree with at most $r\ge1$ publicly scheduled directional messages
can be evaluated with error at most $1/24$ in at most
\[
             \ceil{4\log M+r(\ceil{\log(24r)}+3)}
\]
bits, assuming each message end is known from the prefix and message.
\end{proposition}

\begin{proof}
The upper bounds follow from entropy and support. For the internal
lower bound fix a maximizing local input and put equal mass on one
opposite representative of each feasible transcript. For external
information use one representative of each globally reachable path.

For $P\ge2$ descend to a largest child until the first subtree with
at most two thirds of the leaves. It has at least one third. Subtree
membership is a rectangle test and costs two separate local flags.
On success retain the subtree. On failure remove it. In either case
restrict to the new rectangle specified by the two flags, remove
unreachable leaves and contract unary nodes. Every possible original
path is still followed within the retained tree. Repeating decreases
the count by a factor at most $2/3$ per test. A single leaf costs zero.

For the message bound pad terminated runs and use the uniform local
path predictors of Section~\ref{sec:hash} at message boundaries.
At each turn use fresh cumulative public hashes at thresholds
$u=0,1,\ldots,\ceil{\log M}$, with $h=\ceil{\log(24r)}$ extra bits
and one stop flag per threshold. A candidate of positive predicted
mass $q$ is tested only when it first qualifies, at $u=\ceil{-\log q}$.
Its collision probability if wrong is $2^{-u-h}\le q2^{-h}$.
Previously rejected candidates never need testing again. Summing on
the ideal path gives total error at most $r2^{-h}$. For a true
message of mass $q$ the cost without collision is at most
$2\ceil{-\log q}+h+1$. Incoming probabilities telescope on each
side, so the claimed cap suffices. Use public truncation and defaults
as before, also at variable public stops.
\end{proof}

In particular, for every deterministic exact tree for $f_c$ with
public leaf labels,
\[
             \log P\ge(\log(3/2))R(f_c)/2-\log(3/2).
\]
An unordered monochromatic cover alone supplies no such tree
evaluation procedure. The message bound does give linear compression
when $r\log(2r)=O(I)$. Our scan allows arbitrarily many alternations.

\section{Affine intersections with private pivots}\label{sec:frames}

We begin the second construction with fresh notation. Fix an integer
$d\ge1024$, and take $m,r,t,h,F,K_d$ as in
Theorem~\ref{thm:affine}. We suppress the superscript $\aff$ on
$f_d,\Pi_d$ in the rest of this construction. All vector spaces are
over $\F$. For a finite $n=n(d)$ to be specified in
\eqref{eq:affparams}, let
\[
 V=(\F^{2d})^{n+1},\qquad H_i=\{v\in V:v_{>i}=0\}
                    \quad(0\le i\le n).
\]
Blocks start at zero. Alice has one private level $i\in[1,n]$
and $m$ ordered affine frames $x_c+U_c s$, $s\in\F^d$.
Each offset $x_c\in V$ is arbitrary. Column $p$ of $U_c$ is the
unit vector in slot $p$ of block $i$ plus an arbitrary tail in
$H_{i-1}$. Bob has one private level $j\in[1,n]$ and $m$ frames
$y_c+V_c u$ with pivots in slots $d+p$ of block $j$ and arbitrary
tails in $H_{j-1}$. Levels, offsets and free entries constitute the
local alphabets. Define
\begin{equation}\label{eq:meet}
 f_d=\bigvee_{c=1}^m
 \left[(x_c+\im U_c)\cap(y_c+\im V_c)\ne\varnothing\right].
\end{equation}
In every pair the $2d$ columns are linearly independent. In a
nontrivial combination take the largest level of an owner with
nonzero coefficients. Its active coefficients appear verbatim in
its half of that block. When $i=j$ the block reads both coefficient
vectors. Thus there is at most one pair of meeting coefficients.
Also, for $i,j>L$ the joint span intersects $H_L$ only at zero.
These statements hold for all choices of the tails.

\subsection{An exact protocol}

Put $b=\dim V=2d(n+1)$. Visit pairs in order. For a pair, suppress
the coordinate index and write $U,V'$ for its two direction matrices.
Generate a uniform vector $z$ in the annihilator of their joint span
by sending its bits in increasing block order. Alice sends the first
$d$ bits in each block and Bob the last $d$. At a pivot with tail
$v$ the responsible player sets the bit equal to the dot product
of $v$ with the previously sent lower blocks. All other bits are
fresh fair \emph{private} coins. The $2d$ constraints use distinct
slots, and every assignment of the $b-2d$ free bits has one completion.
This proves uniformity without either party announcing its level.

Exchange $x\cdot z,y\cdot z$. A disagreement certifies disjointness.
If the frames are disjoint then $x+y$ is outside the joint span and
the functional $z\mapsto(x+y)\cdot z$ is nonzero on its annihilator.
Indeed a basis of the span extends by $x+y$, so some linear functional
vanishes on the span and takes value one there. Translation by the
corresponding vector swaps the two classes of $z$. Thus the difference
bit is fair. If the frames meet it is always zero.

Try at most $h$ fresh trials per pair, proceeding to the next pair
upon disagreement. After $h$ agreements run the exact test below.
Stop the whole OR on the first meeting and return zero if none is
found. A visited disjoint pair costs $\sum_{a=1}^h2^{1-a}<2$
trials in expectation and reaches the exact test with probability
$2^{-h}$. At most one intersecting pair is visited. On every fixed
input the expected numbers of trials and exact tests are therefore
at most $2m+h$ and $1+m2^{-h}\le2$, respectively.

\paragraph{Exact test.}
Take a fresh uniform public linear map from $V$ to $\F^{2d+2}$.
Exchange all projected columns and offsets at cost
$F=2(d+1)(2d+2)$ bits. If the projected columns are dependent,
repeat with fresh randomness. Failure probability is at most
$(2^{2d}-1)2^{-(2d+2)}<1/4$ by testing the nonzero combinations.
After $b$ failures exchange the complete frames and decide.
Otherwise solve the projected meeting equation. Inconsistency
certifies disjointness. A unique projected candidate supplies local
points which must agree for a meeting, since every true solution
would project to this candidate.

Compare these points by at most $b$ fresh independent public
one-bit linear hashes. Alice sends her hash and Bob replies with
the mismatch flag. A mismatch certifies disjointness. If all agree,
Alice sends her point in full and Bob returns the exact comparison.
Thus even zero maps, accidental projected solutions and repeated hash
collisions cannot cause an incorrect answer. Both players know all
activity decisions from the public seed and past messages. In
particular a slot for a sampled bit has a public owner even when the
receiver cannot tell whether that bit is forced.

\subsection{An information bound uniform in the prior}\label{sec:charge}

Pad the schedule with known dummies, grouping deterministic strings
of fixed public length as single messages when convenient. At a
directed message let $H$ denote the public seed and preceding messages.
For a message $M$ from Alice let $Q(\cdot\mid Y,H)$ be any predictor
known to Bob with positive mass on the possible messages. Its charge
has expectation
\begin{equation}\label{eq:charge}
 \E\log\frac{p(M\mid X,Y,H)}{Q(M\mid Y,H)}
   = I(X;M\mid Y,H)+\E D_2(p_{M\mid Y,H}\|Q).
\end{equation}
This follows by inserting the true receiver law into the ratio.
Here $X,Y$ again denote complete inputs. There is no unsent private
state reused later, so $I(Y;M\mid X,H)=0$. The same calculation
holds in the reverse direction for Bob. By the chain rule the sum
of expected charges bounds internal information for any prior.

Predict each active sampler bit uniformly. The realized charge is
zero at a free bit and one at a forced bit. Predicting ordinary
deterministic bits uniformly charges one each. Thus a sampling trial,
including the two dot products, charges $2d+2$. Dummies cost zero.
For the final equality routine, at comparison $a$ Bob predicts his
own hash and Alice predicts the match flag, each assigning probability
$1-2^{-a}$ to that prediction and $2^{-a}$ to the alternative.
Matching charges sum to at most $8$, since
$-\log(1-u)\le4u$ for $0\le u\le1/2$ by integration and
$\ln2\ge1/2$. A mismatch at $a$ costs $2a$. On unequal points
the probability of reaching comparison $a$ is $2^{1-a}$,
so the expected mismatch charge is at most
$\sum_{a\ge1}2a\,2^{1-a}=8$.

Predict the final full point by half mass at Bob's point and half
uniform. On equal points the cost is at most one. On unequal points
it is at most $b+1$ and is incurred with probability at most $2^{-b}$,
so its expectation is also at most one. Charge one for the last reply.
Thus $20$ suffices for the routine. There are fewer than $4/3$ expected
projection attempts. The full-frame exchange has probability at most
$4^{-b}$. Conditional on reaching the test, before revealing its
fresh coins, its expected charge is at most
\[
       2F+4^{-b}\,2(d+1)b+20\le2F+2(d+1)+20 .
\]
The expected sum on \emph{each fixed input} is now bounded by
$K_d$ in \eqref{eq:kd}. Averaging proves the all-priors bound for
the same protocol. Since $h\le d$,
\[
                 K_d\le22d^2+42d+60\le23d^2.
\]

\subsection{Whole-vector simulation by slots}\label{sec:batch}

Fix $d$, hence the entire finite schedule. Run $N$ ideal copies
independently by slots with fresh public seeds for the original
protocols. Set $q=\ceil{\sqrt N}$. The simulation uses additional
independent public randomness. We describe it for each slot along a
correctly reconstructed history.

\paragraph{Sampler bits.}
Among $k$ active copies the sender knows the $u$ forced positions
and their values. Send $u$ in $\ceil{\log(N+1)}$ bits.
Try a public list of $2^{u+q}$ independent uniform vectors on the
active copies. Send a failure flag and, on success, the index of
the first vector satisfying all constraints in $u+q$ bits. The
index uses the count sent on the wire. For any admissible vector
$z$, the probability of first success at index $j$ with vector $z$ is
\[
                 (1-2^{-u})^{j-1}2^{-k}.
\]
Hence failure probability is at most $\exp(-2^q)$, and conditional
on success at this slot the free bits are independent fair bits.
This includes $k=u=0$. Only the reconstructed messages enter the
later simulated rules.

\paragraph{Deterministic messages.}
The sender has a word $v$ of padded messages across copies.
The receiver has a product predictor $P$ from the preceding
subsection, with dummies predicted exactly. Send independent public
hash bits of $v$ in chunks of $q$, with a reply after every chunk.
For example, use independent uniform linear forms on a fixed-length
padded encoding. After $\ell$ hash bits accept the first matching word
of mass at least $2^{q-\ell}$ in a fixed order if one exists.
There are at most $2^{\ell-q}$ candidates, so at any potential length
the probability of a wrong collision is at most $2^{-q}$. The true
word qualifies by length $-\log P(v)+2q$. All positive local
predictor masses are bounded below by $2^{-B_d}$ for some fixed
$B_d$ since the single-copy model is finite. Thus
$O_d(N/q+1)$ lengths suffice. Count every potential prefix collision
on the ideal history, avoiding any conditioning on earlier rejections.

\paragraph{Coupling and the cap.}
To couple a sampler to the ideal execution, on current success use
the selected vector, and on failure fill in an independent uniform
admissible vector and continue the ideal execution. By the calculation
above this gives exactly the ideal product law conditional on each
past. Conditioning the entire run on all future successes could bias
earlier messages. For example, with $N=q=2$ start with two free bits
and next force exactly the positions that were one. After $00$ the
second slot succeeds surely, whereas after $11$ it succeeds with
probability $1-(3/4)^{16}$. The coupling uses the unconditional
ideal law throughout.

A union bound over the fixed schedule and $O_d(N/q+1)$ potential
lengths per deterministic slot bounds the probability of a first
simulation failure or wrong decoding by
$O_d(\exp(-2^q)+(N/q+1)2^{-q})$. On the good event, the sampler
indices use their forced-bit charges plus $q$ bits each, and the
deterministic slots use their charges plus rounding and replies.
Total overhead is $O_d(\sqrt N+\log(N+1))$. If $Q_j$ is the ideal
charge of copy $j$, the $Q_j$ are independent at each fixed input
vector, with means at most $K_d$ and a common finite bound $B'_d$.
Applying Markov's inequality to the squared centered sum gives
\[
 \Pr\left[\sum_{j=1}^N Q_j>NK_d+N^{3/4}\right]\le (B'_d)^2/\sqrt N .
\]
Impose the cap $\ceil{NK_d+2N^{3/4}}$ and return a fixed output
upon exhaustion or declared failure. The second $N^{3/4}$ absorbs
all overhead eventually. Use all padded slots, including empty slots.
After a wrong decoding, legal local defaults and fixed padded word
formats suffice. The count, flags and chunk replies determine message
boundaries even after divergence, and the cap is public. We obtain
worst-input whole-vector error $o(1)$ and the asserted rate in
\eqref{eq:affhigh}.

\section{Stability of colored affine cubes}\label{sec:cubes}

For the lower bound we will replace draws of triangular frames by
draws with free directions. This requires control of the colors of
\emph{all} vertices of a frame, conditional on a common starting point.

Let $W=V^m$, $p=md$. Index the $p$ directions on one side by
$a=(c,l)$, each supported in factor $c$ of $W$. Denote the corresponding
copy of $H_i$ by $H_i^a$. For a coloring $F\colon W\to[M]$, root
$w\in W$ and directions $h_a$, the ordered pattern is
\[
              \left(F\left(w+\sum_a s_a h_a\right)\right)_{s\in\F^p}.
\]
In a free draw at $L$ the directions are independent uniform vectors
of $H_L^a$. In a pivot draw at $i$ they are independent uniform
vectors of the specified translates of $H_{i-1}^a$ inside $H_i^a$
for either owner. Distance of two pattern laws means total variation
conditional on the root, averaged over uniform $w$. Applying the same
random shift $s\mapsto s+u$ of the pattern indices in both laws can
only decrease this distance by the triangle inequality.

\begin{lemma}\label{lem:cube}
For every coloring $F$ and interval of levels $J=[l+1,u]$ there is
a number $E_F(J)$ bounding this distance between any two free laws
at levels in $[l,u]$, and between any pivot law at $i\in J$ and any
such free law. For disjoint intervals,
\begin{equation}\label{eq:energy}
 \sum_J E_F(J)^2\le W_0,\qquad
 W_0=\left(2^{2+p(p-1)+2d(p-1)}p\,M^{2^p}\right)^2 .
\end{equation}
\end{lemma}

\begin{proof}
Fix a pattern $\phi\colon\F^p\to[M]$ and distinguished direction
$a$. Let $Z_0=\F^{p-1}$ index the other bits. On $W\times Z_0$ define
the single function
\[
 G(w,z)=\ind_{\{F(w)=\phi(s_a=1,s_{-a}=z)\}} .
\]
For uniform $v\in W\times Z_0$ consider
\[
 \E_{v,h'}\prod_{s\in\F^p}G\left(v+\sum_\nu s_\nu h'_\nu\right)
\]
with independent uniform directions from $H_{i_a}^a\times\{0\}$ at
$a$, and $H_{i_\nu}^\nu\times Z_0$ otherwise. This average is in
$[0,1]$ and is nonincreasing in every level $i_\nu$.
Indeed, fixing all directions except one, the two parallel faces use
the same product function $g$. For averaging $P_K$ over translations
by the remaining subgroup $K$, the average is
$\langle g,P_Kg\rangle=\|P_Kg\|_2^2$. Such averages are self-adjoint
idempotents, and for $K\subset K'$ their product in either order is
$P_{K'}$. Enlarging the group therefore drops the average by
$\|(P_K-P_{K'})g\|_2^2$. The auxiliary space is needed because
differently colored faces can violate monotonicity. On $\F$ with
identity coloring, the event $w=0,w+h=1$ has probability zero
at $h=0$ and $1/4$ for uniform $h$.

Let $Q_{a,\phi}(i)$ be the lifted average at equal levels $i$ and
put $\Delta_{a,\phi}=Q_{a,\phi}(l)-Q_{a,\phi}(u)$. With other
levels anywhere in $[l,u]$, the drop on raising $i_a$ from $L$ to
$L'$ in this range is at most $\Delta_{a,\phi}$ by coordinatewise
monotonicity. In the average of nonnegative squares retain only
auxiliary root zero and the prescribed standard basis for the $p-1$
other auxiliary directions. Their joint probability is $2^{-p(p-1)}$.
The $a$-projection fixes the auxiliary coordinate. At the retained
points the resulting face uses $z=s_{-a}$ and the label bit $1$
built into $G$. Thus, with the other directions free at their
specified levels, we have
\begin{align}
 g_{h_{-a}}(w)
    &=\prod_{s:s_a=1}
      \ind_{\{F(w+\sum_{\nu\ne a}s_\nu h_\nu)=\phi(s)\}},\nonumber\\
 \E_{h_{-a}}\|(P_{H_L^a}-P_{H_{L'}^a})g_{h_{-a}}\|_2^2
    &\le2^{p(p-1)}\Delta_{a,\phi} .\label{eq:anchored}
\end{align}
The square was taken before restricting the auxiliary data.

Replace free directions one at a time in the probability of a fixed
pattern. The zero-face factors are bounded by one and independent of
the changing direction. The root-averaged absolute change per
direction is at most $2^{p(p-1)/2}\sqrt{\Delta_{a,\phi}}$
by \eqref{eq:anchored} and Cauchy--Schwarz.
To compare a pivot draw at $i$ with the free draw at $i$, the
projection difference for direction $a$ becomes
\[
        (P_{H_{i-1}^a}-P_{H_i^a})g_{h_{-a}}(w+e_a),
\]
where $e_a\in H_i^a$ is the pivot shift. Translation preserves the
norm and leaves $P_{H_i^a}g$ invariant. Each previously shifted
direction has density at most $2^{2d}$ relative to its free draw
at $i$. By independence of the draws the joint density is at most
$2^{2d(p-1)}$, even for directions in the same factor. Apply this
factor to the square in \eqref{eq:anchored} before Cauchy--Schwarz.

Connect a pivot law first to the free law at $i$ and then to the
requested free level. Summing the bounds over directions and patterns
allows the choice
\[
      E_F(J)=2^{2+p(p-1)+2d(p-1)}
                         \sum_{a,\phi}\sqrt{\Delta_{a,\phi}} .
\]
There are $pM^{2^p}$ summands. For each, $\sum_J\Delta_{a,\phi}\le1$
by monotonicity, since every filtration step is charged at most once.
Cauchy--Schwarz proves \eqref{eq:energy}.
\end{proof}

\section{Transferring a short protocol to ordinary frames}\label{sec:transfer}

We now fix the size of the input space. In this section $M$ is a
color bound, independent of the earlier transcript count. Set
$C=d^3$, $R_*=2^C$, $\eta=2^{-(C+12)}$, and
\begin{equation}\label{eq:affparams}
 \begin{aligned}
 M&=(2+\eta^{-1})^{\,2^mR_*(2+\eta^{-2})},\\
 B&=2+\ceil{W_0/\eta^2},\qquad
 D=1+\ceil{R_*/\eta^2},\qquad n=B^{2D}.
 \end{aligned}
\end{equation}
Here $W_0$ in \eqref{eq:energy} depends only on $M,p,d$.
These finite parameters are fixed before choosing a protocol.

On an ordinary input the parties hold $m$ pairs of ordered affine
$d$-frames in $\F^{2r}$. For this intermediate problem assume all
$2d$ directions in each pair are jointly linearly independent.
Let $S\subseteq[m]$ be the set of meeting coordinates.

\begin{lemma}[Two-sided resampling]\label{lem:transfer}
A randomized protocol for $f_d$ of depth at most $C$, including the
answer, with worst-input error at most $1/100$ gives a randomized
protocol of the same depth bound for $[S\ne\varnothing]$ with
worst-input error at most $1/16$ on ordinary inputs. The simulating
protocol respects the cap even off this intermediate promise.
\end{lemma}

\begin{proof}
Expose the original coins as a seed $\omega$ indexing finitely many
deterministic behaviors. Each accepting leaf $\tau$ gives a rectangle
$A_\tau\times B_\tau$. Pad by empty rectangles up to $R_*$ choices.
The rectangles and the responses below may depend on $\omega$.

\subsection*{Responses at noisy roots}

For Alice at level $i$, given a root $w\in W$, take independent
uniform pivot directions $U$ at $i$ and a private uniform
$s\in\F^p$. Use offset $x=w+Us$ in product notation, so
$x+Us=w$. Let $a_{i,\tau}(w)$ be the probability that the resulting
local input belongs to $A_\tau$. Define Bob's $b_{j,\tau}$ in the
same way. A level interval as subscript means averaging uniformly over
its levels.

For $L\ge0$ let $P_{S,L}$ average over addition of independent
uniform $H_L$ noise in the factors outside $S$, with zero noise in
$S$. These operators on $L^2(W)$ are self-adjoint projections, nested
in $L$ at fixed $S$. Give Alice a uniform root $w$ and Bob its noisy
version. For $i,j>L$ draw the two local inputs independently given
the roots. The probability of leaf $\tau$ at fixed seed is
\begin{equation}\label{eq:leaf}
                   \langle a_{i,\tau},P_{S,L}b_{j,\tau}\rangle .
\end{equation}
Inside $S$ the frames meet at the common root in that coordinate.
Outside $S$ the noise must belong to the joint direction span for
a meeting. By the pivot property this happens precisely when it is
zero, with probability $2^{-2d(L+1)}\le2^{-2d}$. The chance of any
additional meeting is at most $m2^{-2d}$. We will choose levels so
that this true input law is independent of the seed.

\subsection*{A finite color records all projected responses}

For any $R_*$ functions $b_\tau\colon W\to[0,1]$ there is a coloring
$F\colon W\to[M]$ such that every $P_{S,L}b_\tau$ is within $2\eta$
in $L^2$ of a $[0,1]$-valued function of $F$. For each $S,\tau$
record level zero and record a new projection whenever the distance
from the last recorded one exceeds $\eta$. By nesting the squared
successive distances telescope to at most $\|b_\tau\|_2^2\le1$.
Use at most $2+\eta^{-2}$ slots and round each recorded value down
in steps of $\eta$. The tuple of rounded values is the color. The
indices of the records depend only on the given functions. There are
at most $M$ colors by \eqref{eq:affparams}, and the two approximations
cost at most $\eta$ each.

\subsection*{Resampling one side}

Fix one true local draw through a uniform root, using either a fixed
level in $J=[l+1,u]$ or a uniform mixture of levels there. Write
$a_\tau$ for its response. For the complete local input $X=(i,x,U)$
and a coloring $F$, form its ordered pattern
\[
                    P=(F(x+Us'))_{s'\in\F^p}.
\]
Given a pattern, sample a new legal input from the conditional law
of $X$ given this entire pattern in the unconditional true draw.
For a pattern of probability zero use a fixed legal input. This is
one finite kernel with access only to the pattern.

To define $\widetilde a_{L,\tau}(w)$, start instead with free
directions at $L$ through $w$ and a uniform hidden $s$. Form the
ordered pattern from offset $w+Us$, apply the same kernel and test
membership in $A_\tau$. For $L,L'\in[l,u]$ and $0\le g\le1$,
\begin{align}
 |\langle a_\tau-\widetilde a_{L,\tau},g(F)\rangle|
       &\le E_F(J),\label{eq:resample}\\
 \|\widetilde a_{L,\tau}-\widetilde a_{L',\tau}\|_1
       &\le E_F(J).\label{eq:move}
\end{align}
To prove the first bound, in the true draw $s$ is independent of
the entire input $X$. For fixed $U,s$ the map $w\mapsto w+Us$ is
a bijection, so the joint probability of $X=(i,x,U)$ and $s=s_0$
is $\Pr[i,U]|W|^{-1}2^{-p}$. This independence persists conditional
on $P=P(X)$. Also $P_s=F(w)$. Writing
$k_\tau(P)=\Pr[X\in A_\tau\mid P]$ gives
\begin{align*}
 \E[\ind_{A_\tau}(X)g(F(w))]
 &=\E[\E[\ind_{A_\tau}(X)\mid P,s]g(P_s)]\\
 &=\E[k_\tau(P)g(F(w))].
\end{align*}
Resampling a true pattern thus preserves this integrated expectation.
For each root, the passage to the ordered input pattern is a random
shift of the indices of the rooted pattern. Lemma~\ref{lem:cube}
therefore bounds the error on replacing the true pattern law by the
free law, also after averaging over levels. This proves
\eqref{eq:resample}. For \eqref{eq:move} use the same kernel at
both free levels, take the absolute difference conditional on the
root and integrate the variation bound. These statements hold for
either player. The first is a bound only against tests of the root
color.

\subsection*{One choice of scales for all seeds}

Partition the $n$ levels by a tree of depth $2D$, repeatedly splitting
each interval into $B$ equal consecutive children. Take nested intervals
$I\supset J\supset K$ at depths $2v,2v+1,2v+2$. Make the following
choices in order.
\begin{enumerate}
\item Using only $I,\omega$, form Alice's coloring $F_A$ from the
list of Bob's responses $b_{I,\tau}$.
\item Take Alice's true level $i=\max J$. Use her resampling kernel
with $F_A$ and \emph{free} level $i$ to define
$a_\tau^*=\widetilde a_{i,\tau}$. Form Bob's coloring $F_B$ from
these reference functions before choosing $K$.
\item Use Bob's true level uniform in $K$ and his resampling kernel
with $F_B$. Set the common free level to $L=\min K-1$. Both true
levels exceed $L$. The value $L$ is an allowed free endpoint for
both intervals, and $i$ is allowed for $J$.
\end{enumerate}

There is a single triple of intervals for which
\begin{equation}\label{eq:triple}
 \E_\omega\left[E_{F_A}(J)+E_{F_B}(K)
    +\left(\sum_\tau\|b_{K,\tau}-b_{I,\tau}\|_2^2\right)^{1/2}\right]
       \le3\eta .
\end{equation}
Indeed choose a uniform $v\in\{0,\ldots,D-1\}$ and a uniform branch,
independently of the seed. For either of the first two terms the
coloring is fixed given the seed and the parent. By
\eqref{eq:energy} the conditional mean is at most
$\sqrt{W_0/B}\le\eta$. For a fixed leaf and seed let $Y_s$ be the
$L^2(W)$-valued average of $b_{j,\tau}$ on the depth-$s$ interval
of a random branch. Equal splitting gives conditional mean $Y_s$
for $Y_{s+2}$ given the branch up to depth $s$. Expanding squares,
\[
 \sum_{v=0}^{D-1}\E\|Y_{2v+2}-Y_{2v}\|_2^2
     =\E\|Y_{2D}\|_2^2-\|Y_0\|_2^2\le1 .
\]
Sum over leaves and average over $v$. The third mean is at most
$\sqrt{R_*/D}\le\eta$. Average over the seed as well and then fix
one triple by averaging. In particular the true input ensemble at
this triple remains independent of $\omega$.

\subsection*{Controlling both factors of a leaf}

Fix the triple. At a given seed write $A=E_{F_A}(J)$, $B'=E_{F_B}(K)$,
$d_\tau=\|b_{K,\tau}-b_{I,\tau}\|_2$ and $Z^2=\sum_\tau d_\tau^2$.
Abbreviate $P=P_{S,L}$ and drop $\tau$ on response functions.
Replacing the two sides of \eqref{eq:leaf} in succession gives
\begin{align*}
 |\langle a_i-\widetilde a_L,Pb_K\rangle|
        &\le d_\tau+2\eta+A,\\
 |\langle P\widetilde a_L,b_K-\widetilde b_L\rangle|
        &\le A+2\eta+B'.
\end{align*}
For the first inequality replace $b_K$ by $b_I$ by contraction and
$\|a_i-\widetilde a_L\|_2\le1$, then approximate $Pb_I$ by a function
of $F_A$ and use \eqref{eq:resample}. For the second, move the
projection by self-adjointness. Replace $\widetilde a_L$ by $a^*$
using \eqref{eq:move} and $\|P(b_K-\widetilde b_L)\|_\infty\le1$.
Approximate $Pa^*$ by a function of $F_B$ and apply
\eqref{eq:resample} for Bob. The sum of errors over accepting leaves
is at most
\[
                R_*(2A+B'+4\eta)+\sqrt{R_*}Z .
\]
Its mean over the seed is at most $10R_*\eta$ by \eqref{eq:triple}.
All estimates are uniform in $S$ because the colorings already
record the projections for every $S$. This controls the acceptance
probability without a pointwise approximation of either response.

\subsection*{Implementing the free laws on the ordinary inputs}

For each ordinary pair use a fresh common public affine map
$z\mapsto T+\Lambda z$ from $\F^{2r}$ to $V$, with uniform offset $T$
in $V$ and independent uniform linear part $\Lambda$ into $H_L$.
Each player privately translates
its own ordinary coefficient origin by an independent uniform vector.
It computes the ordered colors on its mapped, translated frames,
samples one hidden input using its kernel, and runs the hidden
protocol with seed $\omega$. One sample per player serves every
leaf. The players use no meeting information and ignore the map and
translations after forming the patterns.

To verify the joint law, in a meeting coordinate use the common
point as both roots $p_0,q_0$. In a disjoint coordinate use the two
given origins. In the latter case $q_0-p_0$ lies outside the joint
direction span. Thus the $2d$ directions, together with this
difference only in the disjoint case, are an independent list of
length $k=2d$ or $2d+1$. Every prescription of their images has
exactly $|H_L|^{2r-k}$ extensions to a linear map by completing a
basis. The direction images on both sides are therefore independent
uniform free vectors. Off a meeting the image difference is an
additional independent uniform vector in $H_L$. The image
$w=T+\Lambda p_0$ is uniform in $V$ independently of the whole linear map.
Bob's root is $w'=w+\Lambda(q_0-p_0)$. Conditioning on the two image
roots leaves the two direction lists independent.

If the original root has coefficient $s_0$ in a frame of directions
$D_A$, its translated image offset is $w+\Lambda D_A(s_0+\alpha)$ for a
uniform private $\alpha$. The marked coefficient is therefore
uniform even when the image directions lose rank. The coefficient
was defined before mapping. We never condition on image rank.
Independent shifts for the two players and fresh maps across
coordinates give the required conditional product law of directions,
shifts and resampling tapes given the two mapped roots and $\omega$.
Consequently the simulated leaf probability is exactly
$\langle\widetilde a_{L,\tau},P_{S,L}\widetilde b_{L,\tau}\rangle$.

The true ensemble at fixed $S$ has error at most $1/100+m2^{-2d}$ for
$[S\ne\varnothing]$ by worst-input correctness and the extra-meeting
bound. The simulated error is at most
\[
       1/100+d2^{-2d}+10R_*\eta
       \le1/100+1024\cdot2^{-2048}+10/4096<1/16 .
\]
All preprocessing is local given public randomness. The conditional
tables are finite and can be treated as mixtures of deterministic
maps. Even outside the ordinary promise the default kernels supply
legal hidden inputs and the protocol costs at most the original cap.
\end{proof}

\section{A Fourier lower bound for an OR of rank tests}\label{sec:rank}

A single-matrix bound would only recover the scale $d^2$, and asking
for all the ranks would change the output requirement. We construct
a witness for the Boolean OR itself. Rank-class Fourier analysis and
polynomial cancellation in powers of the field size appear in the work
of Sherstov and Storozhenko \cite{SS}. The square nodes in our outer
witness are related to the dual polynomial for OR of
\v{S}palek \cite{Spalek}. We give all estimates needed here.

\subsection{Restriction to graphs}

Let Alice and Bob hold arbitrary $r\times r$ binary matrices
$A_c,B_c$, $c\in[m]$, and put $M_c=A_c+B_c$. An ordinary protocol
as in Lemma~\ref{lem:transfer} yields a protocol with the following
acceptance bounds at the same cost.
\begin{itemize}
\item If every $M_c$ is nonsingular, the acceptance probability is at
most $1/16$.
\item If exactly one $M_c$ has nullity one and all others are
nonsingular, acceptance is at least $15/32$.
\item In every other case we use only that acceptance lies in $[0,1]$.
\end{itemize}
For each coordinate independently choose a uniform public nonzero
linear form $\lambda_c$ on $\F^r$. Take the graphs of $A_c$ and
$B_c$ over $\lambda_c(u)=1$, with directions over
$\lambda_c(u)=0$, choosing ordered bases locally. These are affine
$d$-frames in $\F^{2r}$. Their direction intersection is the graph
over $\ker M_c\cap\ker\lambda_c$. Meeting requires a vector in
$\ker M_c$ with $\lambda_c(u)=1$. Nonsingular sums therefore give
independent directions and no meeting. For a one-dimensional kernel
with generator $v$, the probability of $\lambda_c(v)=1$ is
$2^{r-1}/(2^r-1)>1/2$. On this event the directions are independent
and there is a meeting. On the complementary event we use only
nonnegative acceptance. This proves the bounds, including the factor
$(1/2)(15/16)$.

\subsection{Two nearly concentrated laws with small Fourier difference}

Let $U_z$ be uniform on matrices of nullity $z$, $0\le z\le r$.
For a matrix $T$ write
$\chi_T(M)=(-1)^{\sum_{a,b}T_{ab}M_{ab}}$.
The quantity $\E_{U_z}\chi_T$ depends only on $j=\rank T$ by
invariance under invertible row and column operations, which induce
transitive operations on dual rank classes. It is a polynomial in
$2^z$ of degree at most $j$. Indeed, the probability that the first
$j$ columns vanish is
\begin{equation}\label{eq:columns}
               \prod_{l=0}^{j-1}\frac{2^z-2^l}{2^r-2^l}.
\end{equation}
The kernel is uniform among $z$-spaces, so this follows by counting
ordered independent $j$-tuples inside the kernel and in the whole
space. The formula includes zero when $j>z$. Expand the zero-column
indicator as $2^{-rj}$ times the sum of characters supported in
these columns, by multiplying the individual bit tests. After
averaging, the rank-$j$ term has positive coefficient independent
of $z$. Starting with the constant character, solve inductively for
each rank average using \eqref{eq:columns}.

Set
\[
 a=\ceil{\log(2^{14}m)},\qquad b_0=\floor{r/2},\qquad
 \cZ=\{0,1,a,a+1,\ldots,b_0\},\qquad x_z=2^z .
\]
For $2^k\le d<2^{k+1}$ with $k\ge10$ we have
$a\le k+15\le2^k/16\le d/16$ by induction. Thus these nodes are
distinct and $|\cZ|-1=b_0-a+2\ge3r/8$.
Divide each weight $1/\prod_{z'\ne z}(x_z-x_{z'})$ by the weight
at index zero, obtaining $u_0=1$, $u_1<0$. They annihilate all
polynomials of degree at most $|\cZ|-2$. In fact the polynomial
$\prod_{z'\ne z}(x-x_{z'})/(x_z-x_{z'})$ equals one at $x_z$ and
zero at the other nodes. Their linear combination with coefficients
given by the polynomial's values agrees with it at all nodes, hence
identically by the degree bound. Compare coefficients of
$x^{|\cZ|-1}$.

For $z\ge a$, cancellation of the factor $2^z-1$ gives
\begin{equation}\label{eq:weight}
 |u_z|=\frac{1}{2^z-2}
  \prod_{a\le j<z}\frac{2^j-1}{2^z-2^j}
  \prod_{z<j\le b_0}\frac{2^j-1}{2^j-2^z}
   \le 8\,2^{-z}.
\end{equation}
Each factor of the first product is at most one. The last product
is at most four because
$\prod_{i\ge1}(1-2^{-i})\ge(1/2)(1-\sum_{i\ge2}2^{-i})=1/4$.
The prefactor is at most $2^{1-z}$.

Normalize the positive and negative parts of $\sum_z u_z U_z$
separately to probability measures $\mu_0,\mu_1$. Their common
normalizer is at least one by the constant moment and $u_0=1$.
Each misses its main class, of nullity zero and one respectively,
with probability at most
\[
                   16\,2^{-a}\le1/(1024m).
\]
Set $\bar\mu=(\mu_0+\mu_1)/2$ and $\sigma=(\mu_0-\mu_1)/2$.
All character sums against $\sigma$ at ranks below $|\cZ|-1$ vanish
by the polynomial property.

We claim that every character satisfies
\begin{equation}\label{eq:fourier}
               \left|\sum_M\sigma(M)\chi_T(M)\right|
                       \le 2^{-r^2/8}.
\end{equation}
The number of matrices of rank $j$ is
\[
 N_j=\frac{\prod_{l<j}(2^r-2^l)^2}{\prod_{l<j}(2^j-2^l)}
        \ge 2^{2rj-j^2}/16 ,
\]
where products start at zero. Count factorizations through a full
column rank and a full row rank matrix and divide by changes of basis
in dimension $j$. The same product bound as in \eqref{eq:weight}
gives the inequality. Let $s_z$ be the mass of $\sigma$ on its
nullity-$z$ class. The measure is uniform within each class and
$\sum_z|s_z|\le1$. Its density $H(M)=2^{r^2}\sigma(M)$ against uniform
satisfies
\[
       \|H\|_2^2=2^{r^2}\sum_z s_z^2/N_{r-z}\le16\cdot2^{b_0^2}.
\]
The characters are an orthonormal basis under normalized counting
measure, since any nontrivial character has mean zero by flipping
a participating bit and there are as many characters as matrices.
Hence the sum of squared coefficients is $\|H\|_2^2$. Coefficients
are constant on each rank orbit. A surviving rank $j\ge3r/8$ has
$2rj-j^2\ge39r^2/64$, so each squared coefficient is at most
\[
             2^{8+b_0^2-39r^2/64}\le2^{-r^2/4}.
\]
Here $8\le7r^2/64$ for $r\ge1025$. This proves \eqref{eq:fourier}.

\subsection{Cancellation across the number of singular coordinates}

For a binary word $e\in\{0,1\}^m$ draw independent sums $M_c$
from $\mu_{e_c}$. Draw the tuple $A$ independently uniformly and
put $B=A+M$. Let $p_l$ be the protocol's acceptance averaged over
uniform $e$ of weight $l$ and these inputs. Missing the intended
class in any coordinate costs at most $1/1024$, so
\[
       p_0\le1/16+1/1024<1/12,\qquad
       p_1\ge(15/32)(1-1/1024)>2/5.
\]

Use the same interpolation rule, normalized at zero, on the integer
nodes
\[
           0,\quad 1,\quad 128j^2\quad(1\le j\le t).
\]
All lie in $[0,m]$. The weights $v_l$ annihilate degrees at most
$t$, and $v_0=1$, $v_1=-\prod_j128j^2/(128j^2-1)\le-1$.
Factoring the differences of squares gives
\begin{align*}
 |v_{128j^2}|&=\frac1{128j^2-1}
       \prod_{\substack{1\le i\le t\\i\ne j}}\frac{i^2}{|i^2-j^2|}\\
   &=\frac{2(t!)^2}{(128j^2-1)(t-j)!(t+j)!}
       \le\frac2{127j^2}.
\end{align*}
The tail has absolute sum at most $4/127$, since $\sum j^{-2}\le2$
by telescoping $1/(j(j-1))$ for $j\ge2$. By the constant moment
$|v_1|\le1+4/127$, so the total absolute weight is below three.
With sums over these nodes only,
\begin{equation}\label{eq:corr}
     \left|\sum_l v_l p_l\right|
             \ge2/5-1/12-4/127>1/4.
\end{equation}
No accuracy assumption was imposed on the other layers.

Expand $\bigotimes_c(\bar\mu+(-1)^{e_c}\sigma)$.
For the subset $T$ of $\sigma$-positions, the mean sign on layer
$l$ is
\[
          \sum_{s=0}^{|T|}(-2)^s\binom{|T|}s\frac{(l)_s}{(m)_s},
 \qquad (x)_s=x(x-1)\cdots(x-s+1),\quad (x)_0=1 .
\]
This follows by expanding $\prod_{c\in T}(1-2e_c)$ and counting
the chance of ones at $s$ specified positions. The expression is a
polynomial in $l$ of degree at most $|T|$. The sum with weights $v_l$
therefore cancels every term with $|T|\le t$.

For a remaining signed product measure $\nu$ and one rectangle with
indicator sides $a,b$, the contribution before its scalar coefficient
is
\[
        \E_{A\ {\rm uniform}} a(A)\sum_M\nu(M)b(A+M)
               =\langle a,\nu*b\rangle .
\]
Product characters diagonalize this convolution because
$\chi(A+M)=\chi(A)\chi(M)$. The eigenvalues are products of
character sums. Each $\bar\mu$ factor contributes magnitude at most
one and each $\sigma$ factor at most $2^{-r^2/8}$ by
\eqref{eq:fourier}. Expanding in the orthonormal basis and using
$\|a\|_2,\|b\|_2\le1$ bounds the displayed absolute value by
$2^{-(t+1)r^2/8}$. For a depth-$C'$ protocol including the answer
there are at most $2^{C'}$ accepting rectangles per fixed tape.
Sum over at most $2^m$ subsets and total absolute layer weight less
than three, and average over tapes. Equation~\eqref{eq:corr} implies
\begin{equation}\label{eq:ranklow}
 \tfrac14\le3\cdot2^{m+C'-(t+1)r^2/8},
 \qquad C'\ge(t+1)r^2/8-m-4
\end{equation}
since $\log 12<4$.

\begin{proof}[Completion of Theorem~\ref{thm:affine}]
Write $R=R(f_d)$. Repeat an optimal protocol 201 times with independent
coins, take Bob's majority and append this one answer bit. For the
number $X$ of wrong trials, $\E 2^X\le(4/3)^{201}$ on every input.
Thus
\[
 \Pr[X\ge101]\le(4/3)^{201}2^{-201/2}
       =(1-1/9)^{201/2}\le\exp(-201/18)<1/100 .
\]
If $201R+1\le C=d^3$, Lemma~\ref{lem:transfer} and the graph
restriction yield \eqref{eq:ranklow} at cap $C'=201R+1$.
If $201R+1>C$, the same lower inequality on this cap follows
immediately from $t+1\le d$, $r\le2d$ and $(t+1)r^2/8\le d^3/2$.
This proves the first inequality of \eqref{eq:afflow} in both cases.
Finally $t+1>\sqrt{d/128}$ and
$d+5<d^{5/2}/(16\sqrt{128})$ for $d\ge1024$, giving the strict
second inequality. The upper bounds were established in
Sections~\ref{sec:charge} and~\ref{sec:batch}.
\end{proof}

\section{Scope and remaining questions}\label{sec:limits}

Both examples lose the proposed universal coefficient even when the
function is allowed an arbitrary finite onset. Both use very large
alphabets. The first pays for one unmarked mismatch at most once,
and the second pays for at most one true intersection. Their direct
simulations can have enormous overhead constants depending on the
fixed task. For instance, at $d=1024$ the bounds are
$K_d=21{,}033{,}040$ and $R(f_d^\aff)\ge3{,}143{,}643/1608$.
The separation is asymptotic in the family parameter. The transfer
lemma uses jointly independent ordinary directions, and the exact
sampler uses the triangular pivot structure. Neither proof extends
these steps to arbitrary dependent frames.

The optimal quantitative separation remains open here. For example,
what is the largest possible $R(f)$ for total Boolean tasks with
$\IC_0(f)\le I$ as a function of $I$? The second family gives
growth at least of order $I^{5/4}$ by taking
$d=\floor{\sqrt{I/23}}$ for large $I$. The first family's depth
depends on a Ramsey bound, so its parameter ratio by itself gives
no optimal exponent. It would also be useful to bound the smallest
block length needed to see a prescribed saving and to determine how
many alternations are necessary in deterministic examples.

For external information the cost of a protocol is
$I(X,Y;\cT\mid Z)$. Proposition~\ref{prop:controls} explains why
small local transcript counts alone cannot give a comparable
worst-prior external bound for an exact deterministic public-label
tree. The question of a separation from $R$ for prior-free zero-error
external information of total Boolean functions, allowing private
randomness, is left open here. Neither construction makes a claim
about that minimum.

\paragraph{Exact finite checks.}
The accompanying \texttt{verify\_certificates.py} uses integers and
rational arithmetic. Two implementations check the scan and its
rectangles on small products of inputs. Further checks include
seed-sensitive prediction, the tagged stopping rule, the coupled
array calculation, capped simulation and translated affine patterns.
They cover $167{,}938$ Cartesian pairs in the independent scan test,
$114{,}688$ affine assignments and $1{,}835{,}008$ graph slices.
At $d=1024$ the program forms the signed rank weights at all $491$
nodes, checks the $490$ zero moments of degrees $0$ through $489$
and checks the nonzero moment at degree $490$. These are finite
checks of identities and examples. The proofs for general parameters
are independent of the program.

\paragraph{Scoped Lean 4 certificate.}
An accompanying Lean~4.34.1 development with mathlib verifies
153 public theorems covering the marked-tree decision rule,
monochromatic transcript rectangles, local transcript counts and
conditional entropy bounds, tagged stopping, clipping and residual
estimates, triangular pivot independence, annihilator sampling,
exact affine-intersection decisions, Walsh convolution bounds,
subgroup projection identities, and conditional rate estimates.
All declarations pass the build and fresh kernel replay, and every
listed theorem depends only on a subset of
\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
The construction of the hard distributions, the full communication
lower bounds, the vector simulators, and the passage to the
fixed-function communication limit remain in the manuscript.
The accompanying \texttt{LEAN\_SCOPE.md} records the precise
statements and hypotheses of the mechanized results.

\end{document}